\documentclass[11pt,a4paper]{article}
\usepackage[left=25mm,right=25mm,top=20mm,bottom=22mm]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Failure of the square-root scale in metric cotype},pdfauthor={Jim Broadbent}}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathcal T}
\newcommand{\TV}{\mathrm{TV}}
\newcommand{\Lip}{\operatorname{Lip}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\dd}{\,\mathrm d}
\newtheorem*{thm}{Theorem}
\newtheorem*{cor}{Corollary}
\newcommand{\Prb}{\mathbb P}
\newtheorem*{ranks}{Noisy ranks lemma}
\newtheorem*{lemma}{Observation lemma}
\begin{document}
\begin{center}
{\LARGE\bfseries Failure of the square-root scale in metric cotype\par}
\medskip
{\large Jim Broadbent\par}
\smallskip
15 December 2026
\end{center}
\begin{abstract}
The infimum of the universal scaling exponents in metric cotype is
$1/2$. We show that this infimum is never attained. For each real
$q\ge2$ and $\beta>0$ we construct a separable Banach space of
Rademacher cotype $q$ in which the metric cotype inequality with
fixed constant requires side length at least a constant times
$\sqrt n\,(\log n/\log\log n)^\beta$. This holds for both sign and
ternary steps. The construction keeps a common Gaussian observation
available while combining tests. Above two, smoothed ranks locate
the coordinates where a centre predicts the point poorly. At two,
the overlap of Gaussian densities provides the localisation directly.
\end{abstract}

\noindent
How long must the sides of a discrete torus be for metric cotype to
follow from Rademacher cotype? In earlier work \cite[Theorems 1 and 2]{B}
we proved the sign-step inequality at every multiple of four
$m\ge A_\delta n^{1/2+\delta}$ for each $\delta>0$, and showed that
one cannot go below order $\sqrt n$. These bounds leave open whether
a sufficiently large constant times $\sqrt n$ works.
We answer this question by constructing maps whose half-turns
are uniformly long and whose simultaneous unit steps are uniformly short.

Write $\Z_m=\Z/m\Z$ and let $e_i$ denote the $i$th coordinate vector. By first-moment cotype $q$ with constant $C$
we mean that for every finite family $(v_i)$ and independent uniform
signs $\sigma_i$,
\[
  \Big(\sum_i\|v_i\|^q\Big)^{1/q}
       \le C\,\E_\sigma\Big\|\sum_i\sigma_i v_i\Big\|.
\]
This implies the corresponding $q$-th moment bound by Jensen's inequality.

\begin{thm}
Let $2\le q<\infty$, $\alpha=1-2/q$ and $\beta>0$. Put
$B=q/2+2$ for $q>2$ and $B=2$ for $q=2$.
There is a separable real Banach space $X$ of first-moment Rademacher
cotype $q$ with constant at most $2^{1+\alpha}B^\beta$.
For all sufficiently large $n$, with $m=4\lceil\sqrt n\rceil$, there is
$f:\Z_m^n\to X$ such that
\[
 \min_{x,i}\|f(x+(m/2)e_i)-f(x)\|\ge1,\qquad
 \max_{x,\,\xi\in\{-1,0,1\}^n}\|f(x+\xi)-f(x)\|
 \lesssim_{q,\beta} m^{-\alpha}
 \left(\frac{\log\log n}{\log n}\right)^\beta .
\]
\end{thm}
\noindent
In particular one can prescribe any fixed power of $\log n$ as a gain
by increasing $\beta$. The space may depend on that power.
The same space works for every positive even side.

\begin{cor}
Let $X$ be as in the theorem and $n$ sufficiently large in terms of
$q,\beta$. Let $M$ be positive and even. Suppose every $g:\Z_M^n\to X$
satisfies the metric cotype inequality \cite{MN} in the form
\begin{equation}\label{metric}
 \left(\sum_i\E_x\|g(x+(M/2)e_i)-g(x)\|^q\right)^{1/q}
 \le\Gamma M\left(\E_{x,\xi}\|g(x+\xi)-g(x)\|^q\right)^{1/q},
\end{equation}
where $\Gamma>0$, $x$ is uniform and $\xi$ independently has any given law on
$\{-1,0,1\}^n$. Then
\[
 \Gamma(1+M/\sqrt n)\gtrsim_{q,\beta}
 \left(\frac{\log n}{\log\log n}\right)^\beta .
\]
\end{cor}

\clearpage

\paragraph{The idea.}
A centre that predicts all but a few coordinates lets us smooth a
function at a cost governed by the number of exceptions. One step
can change which centre to use. Above two we test a centre by
evaluating a tangent plane at a Gaussian displacement. We can then
pay for moving the base point by translating the displacement.
The decisive point is to keep the same noise as an argument through
every pointwise product. Only the final average pays for translating
its law.

\section{The principle behind the norm}

Write $b=\lceil\sqrt n\rceil$, $\Delta=1/b$ and $d=2n$.
Identify the torus with a set $D\subset[0,1]^d$ by walking around the
boundary of a unit square in each factor, $b$ steps to a side. A half-turn
changes some real coordinate by one. A simultaneous step $x'=x+v$ in
the cube satisfies
\[
                 \|v\|_\infty\le\Delta,\qquad \|v\|_2\le 2 .
\]
We give real measures on $D$ a norm. At levels $0\le j\le K$ take symmetric
classes $\T_{j,u}$ of tests bounded by one, increasing in $u$ and zero
for $u<1$. Let $F_{j,u}(\mu)$ be the supremum of $\sum_x\mu(x)f(x)$
over the class. Put
\[
 N_j=\int F_{j,u}\dd\pi_\alpha(u),\qquad
 N=\sum_{j\ge0}\lambda^j N_{\min(j,K)},\qquad 0<\lambda<1,
\]
where $\pi_\alpha$ has density $\alpha u^{-1-\alpha}$ on $[1,\infty)$
if $\alpha>0$, and $\pi_0$ is unit mass at $\infty$. Monotonicity gives
measurability. Each $N_j$ is a seminorm bounded by total variation,
and $N_K$ will separate points. For $0<t\le1$ the integral of $F_{j,tu}$ is
$t^\alpha N_j$ by substitution. For $t>1$ it is at most $t^\alpha N_j$.

Take any finite family $\mu_i$, independent uniform signs $\sigma_i$,
and positive $\theta_i$ with $\sum_i\theta_i^2=1$. Write
\[
 S=\sum_i\sigma_i\mu_i,\qquad
 U_j=\sum_i\theta_i^{1+\alpha}N_j(\mu_i),\qquad V_j=\E_\sigma N_j(S).
\]
Repeat $U_K,V_K$ for $j>K$. For $0<\eta<1/8$ we will prove
\begin{equation}\label{goal}
 U_j\le 2^\alpha\sqrt3\,V_{j+1}+8\eta^{1-\alpha} V_K \qquad (j\ge0).
\end{equation}
If $32\eta^{1-\alpha}\le\lambda^K$, summing with weights $\lambda^j$
gives $\sum_i\theta_i^{1+\alpha}N(\mu_i)\le
2^{1+\alpha}\lambda^{-1}\E N(S)$, since $\E N(S)\ge
\lambda^K V_K/(1-\lambda)$ and $\sqrt3+1/4<2$. Take the supremum over $\theta$.
Since $(1+\alpha)q/(q-1)=2$, the left side becomes
$(\sum_i N(\mu_i)^q)^{1/q}$.

\paragraph{Combining before averaging.}
The elementary product of Cheng and Liu \cite[Lemma 2.3]{CL} is
\[
  P_\sigma(a)=\operatorname{Im}\prod_i(1+\mathrm i\sigma_i a_i),
  \qquad \E_\sigma\sigma_iP_\sigma(a)=a_i.
\]
On the Euclidean unit ball it is bounded by $\sqrt e$ and
$\sqrt e$-Lipschitz for the $\ell_1$ distance. Indeed
$\prod(1+a_i^2)\le e$ and the same bound holds with any factor omitted,
so every partial derivative has modulus at most $\sqrt e$.
We apply it to $a_i=\theta_i P_i$ for scalar fields $|P_i|\le1$.
A change costing $u\theta_i$ in input $i$ thus costs at most
$\sqrt e\,u$ in the output. Composing all inputs with the same map
commutes with this product. Averaging generally fails to commute with
it. We only move averages through the \emph{linear} operation
$\E_\sigma\sigma_i$.

\paragraph{Why a second argument is needed.}
If one just used all $u$-Lipschitz tests in the maximum metric, the
product would give $U_j\le\sqrt e\,V_j$ directly, by pairing and
integrating at scales $u\theta_i$. But the distance between two
point masses would be the integral of $\min(2,u\|x-x'\|_\infty)$,
of order $\Delta^\alpha$ on a nonzero step for $q>2$. We separate
the position $x$ used to locate a centre from the reading $z$, setting
$z=x$ only at the end.

\paragraph{Smoothing a reading.}
Say $c$ is good for $x$ at $(s,\tau)$ if at most $s$ coordinates
differ by more than $\tau$. There is an averaging operator $T_c$ on
functions of $z\in[0,1]^d$ such that, for the maximum metric,
\begin{equation}\label{smooth}
 \Lip T_c g\le \min(2\Lip g,C_0\sqrt{s}\,\|g\|_\infty/\tau),
 \qquad |T_c g(x)-g(x)|\le 2\tau\Lip g\quad(c\text{ good}).
\end{equation}
Indeed, shorten all deviations from $c$ towards zero by the
$(s+1)$st largest absolute deviation, stopping at zero. Use threshold
zero if $s\ge d$. The map is $2$-Lipschitz since the threshold is
$1$-Lipschitz, and the output differs from $c$ on at most $s$ coordinates.
Add independent noise supported in $[-\tau,\tau]$ to each coordinate,
clip to the cube and average. This proves the approximation and the
first Lipschitz bound. For the other bound use density
$\tau^{-1}\psi^2(t/\tau)$ for a smooth nonnegative function $\psi$ supported in
$[-1,1]$ with $\|\psi\|_2=1$. The product square root has orthogonal
partial derivatives of $L_2$ norm $\|\psi'\|_2/\tau$, since
$\int\psi\psi'=0$. Translation by $h$ therefore changes the density
in $L_1$ by at most $2\|\psi'\|_2\|h\|_2/\tau$ by integration and
Cauchy--Schwarz. Two shortened points differ in at most $2s$ places.
This proves \eqref{smooth}. Fix $C_0\ge\max(2,4\sqrt2\|\psi'\|_2)$ throughout.

\section{Noisy estimates of the largest deviations}

Here $q>2$. Fix $K\ge1$ and $\eta$ first. Write $L=\log(4n)$
and take $K\le L$. Starting with $M_0=1$, for $0\le a<K$ put
\begin{equation}\label{scales}
 \tau_a=\frac{\eta}{M_a},\qquad D_a=\frac{L^2}{\tau_a},\qquad
 r_a=\left(\frac{D_a^\alpha}{\eta}\right)^{1/(1-\alpha)},\qquad
 s_a=\left\lceil\left(\frac{L^5 r_a}{\eta\tau_a^2}\right)^2\right\rceil,
 \qquad M_{a+1}=\frac{C_0\sqrt{s_a}}{\tau_a}.
\end{equation}
Assume $L\ge 2^{16}$ and $M_K\le n^{(1-\alpha)/4}$, which hold eventually
at fixed depth. In particular $s_a\le d$. The meaning of the choices
is that $\tau_a M_a=\eta$ controls smoothing error,
$r_a^{\alpha-1}D_a^\alpha=\eta$ controls transport cost, and $s_a$
makes the noise in each score small.

Let $Y_a$ be independent $N(0,r_a^2 I_d)$ vectors. Write $Y=(Y_a)_{a<K}$.
For a step $x'=x+v$ and a set $I$ of blocks let $v_{I}$ denote the
tuple with $v$ in the indicated blocks and zero elsewhere. Set
\[
 b_\zeta(I)=\Delta\left(\zeta+\sum_{a\notin I}D_a\right).
\]
\subsection*{Random thresholds for the largest coordinates}

Fix $1\le s\le d$. Write $R(w)$ for the average of the $s$ largest
absolute coordinates of $w\in\R^d$. Thus $sR(w)=K(s,w;\ell_1,\ell_\infty)$
is the support function of $\{u:\|u\|_\infty\le1,\ \|u\|_1\le s\}$.
A tie can make the maximising direction jump. Add independent Laplace
noise to every coordinate before choosing the direction. The key is
that \emph{exactly $s$ places are awarded}, whatever the dimension.

\begin{ranks}
Let $W_i$ be independent with density $e^{-|t|/\rho}/(2 \rho)$, $\rho>0$.
For $0<T<\infty$ let $R_T$ be $R$ with each summand capped at $T$.
Put $A(w)=\E R_T(w+W)$. Then $A$ is continuously differentiable and,
writing $g=\nabla A$ and $\delta=\|v\|_\infty$, we have
\[
 \|g\|_1\le1,\qquad \|g\|_2\le s^{-1/2},\qquad
 \|g(w+v)-g(w)\|_2\le\frac{8\delta}{\rho\sqrt{s}}.
\]
Moreover $A(w)\ge A(0)$, $g(0)=0$ and
$|A(w)-R_T(w)|\le \rho(1+\log(d/s))$.
\end{ranks}

\begin{proof}
Let $p_i$ be the probability that $|w_i+W_i|$ wins a place in the
top $s$, ranking before capping. Ties and hits on the cap have probability
zero. The coordinate difference quotients are bounded by $1/s$, so
corresponding partial derivatives are given by bounded convergence.
\[
 sg_i(w)=\E\left[\operatorname{sign}(w_i+W_i)
    \mathbf1_{\{i\ {\rm wins},\ |w_i+W_i|<T\}}\right].
\]
Thus $s|g_i|\le p_i$ and $\sum p_i^2\le\sum p_i=s$.

Condition on the other noises. To win, coordinate $i$ must beat the
$s$th largest of the other absolute values, say $t$ (zero if $s=d$).
Under the same noises this threshold moves by at most $\delta$.
For either sign $\epsilon=\pm1$ let
$Q(u)=\Prb\{\epsilon(w_i+W_i)>u\mid W_{-i}\}$.
The corresponding contribution before attaching the sign is
\[
                     Q(t)-Q(\max(t,T)).
\]
The log of a Laplace
tail is $1/\rho$-Lipschitz, by comparing the density with its translate
and integrating. Each term therefore changes by at most
$(e^{2\delta/\rho}-1)Q(t)$, allowing $\delta$ each for the threshold
and for $w_i$. Sum over both signs and remove the conditioning to obtain
\[
             s|g_i(w+v)-g_i(w)|\le 2(e^{2\delta/\rho}-1)p_i .
\]
For $\delta\le \rho/2$, use $e^{2\delta/\rho}-1\le4\delta/\rho$, take the Euclidean norm and use $\sum p_i^2\le s$.
Longer segments follow by subdivision. This also proves continuity.

Each $|w_i+W_i|$ stochastically dominates $|W_i|$ since a centred
interval captures the most Laplace mass. Independence and monotonicity
give the minimum at zero. Finally
$|R_T(w+W)-R_T(w)|\le R(W)$ by the triangle inequality on each
subset of $s$ indices. For $a=\rho\log(d/s)$,
\[
 \E R(W)\le a+s^{-1}\sum_i\E(|W_i|-a)_+=a+\rho .
\]
\end{proof}

\paragraph{From ranks to a score.}
At resolution $(s,\tau)=(s_a,\tau_a)$ take $T=\tau$ and $\rho=\tau/(16L)$.
Define $H(w)=8(A(w)-A(0))/\tau$ and $G=\nabla H$. As $1+\log(d/s)\le2L$,
the approximation error for $A$ is at most $\tau/8$. Thus $H\ge0$,
$H(0)=0$, $G(0)=0$, and if at least $s$ deviations exceed $\tau$,
then $R_T(w)=\tau$ and $H(w)\ge6$. We have proved
\begin{equation}\label{grad}
 \|G\|_1\le8/\tau,\quad \|G\|_2\le8/(\tau\sqrt s),\quad
 \|G(w+v)-G(w)\|_2\le\frac{1024 L\|v\|_\infty}{\tau^2\sqrt s}.
\end{equation}
The Laplace variables $W$ have now been integrated out. Only the Gaussian
variables $Y$ remain as arguments of the tests.
\subsection*{Transporting a common observation}
\begin{lemma}
For every $c\in D$ there is a measurable $h_c(x,y)\in[0,1]$ with
$h_c(c,y)=1$ for all $y$. If $h_c(x,y)>0$, then $c$ is good for $x$
at every $(s_a,\tau_a)$. For every nonempty list $C\subseteq D$ of
size at most $n^2$, every step and every set $I$ of moved blocks,
\begin{equation}\label{osc}
 L^2\,\E\max_{c\in C}|h_c(x,Y+v_I)-h_c(x',Y)|
 \le 12 b_\eta(I)\qquad(L\ge 2^{16}).
\end{equation}
\end{lemma}
\begin{proof}
Put $w=x-c$ and use the scores from \eqref{grad} to define
\[
 F_c(x)=\sum_a H_a(w),\quad Z_c(x,y)=\sum_a\ip{G_a(w)}{y_a},
 \quad P_c(x,y)=F_c(x)+Z_c(x,y).
\]
Take $h_c(x,y)=\mathbf1_{\{F_c(x)\le4\}}[2-P_c(x,y)]_0^1$, where
brackets mean clipping. The first two assertions follow from the score
bounds. To see why moving the noise helps, expand
\begin{align*}
 P_c(x',Y)-P_c(x,Y+v_I)
 &=\sum_a\big(H_a(w+v)-H_a(w)-\mathbf1_{a\in I}\ip{G_a(w)}v\big)\\
 &\quad+\sum_a\ip{G_a(w+v)-G_a(w)}{Y_a}.
\end{align*}
For a moved block the first line costs at most
$2048 L\Delta/(\tau_a^2\sqrt{s_a})\le2048\eta\Delta/L^4$ by
integrating \eqref{grad} and using $\|v\|_2\le2$, $r_a\ge1$ and
\eqref{scales}. For an unmoved block use $8\Delta/\tau_a$.
Each summand on the second line is centred Gaussian with standard
deviation at most $1024r_a L\Delta/(\tau_a^2\sqrt{s_a})
\le1024\eta\Delta/L^4$.

For $N$ centred Gaussians of standard deviation at most $t$, the
mean maximum of their absolute values is at most $t\sqrt{2\log(2N)}$.
Indeed the exponential moment of their maximum in modulus is bounded
by $2N\exp(u^2t^2/2)$ at $u>0$. Apply Jensen and optimise.
Use this with $N\le n^2$, without assuming independence across centres.
After summing over $K\le L$ blocks and multiplying by $L^2$, the
expected maximum for the uncut scores is at most
\[
 8\Delta\sum_{a\notin I}D_a+
 2048\eta\Delta\left(L^{-1}+L^{-1/2}\right).
\]

Both $Z_c(x,Y+v_I)$ and $Z_c(x',Y)$ have means of modulus at most
$16\eta/L^4$. Their standard deviations are bounded by
$\sum_a 8r_a/(\tau_a\sqrt{s_a})\le8\eta/L^4$. By the Gaussian tail bound,
the probability that either exceeds one in modulus anywhere on the
list is at most $4n^2\exp(-L^8/(512\eta^2))\le e^{-L^2}$.
Otherwise the indicator makes no difference and clipping contracts.
On the exceptional event pay one. Since $\eta^{-1}\le M_1\le M_K\le
n^{1/4}$, we have $L^2 e^{-L^2}\le\eta\Delta$. This proves
\eqref{osc}. The very same estimate holds with intercept one in the clip.
\end{proof}

\paragraph{Choosing a centre.}
For $t=(h_c(x,y))_{c\in C}$ put
$\pi_c(x,y)=t_c^L/\max(1,\sum_l t_l^L)$.
The weights sum to at most one, with equality if some $t_c=1$.
Their Lipschitz constant from $\ell_\infty$ to $\ell_1$ is at most
$2e^2 L$. Indeed, writing $A=\sum t_c^L$, the sum of absolute directional
derivatives of the numerators in a unit direction is at most
$L|C|^{1/L}A^{1-1/L}\le e^2L\max(1,A)$ by H\"older.
Differentiate the quotient along a segment on either side of $A=1$
and use continuity. Since $24e^2/L\le1$, \eqref{osc} gives
\begin{equation}\label{choice}
 \E\sum_{c\in C}|\pi_c(x,Y+v_I)-\pi_c(x',Y)|\le b_\eta(I).
\end{equation}
\section{The space and its cotype above two}

For $1\le u<n$ read a field $P$, bounded in absolute value by one, as
\[
                    f(x)=\E_Y P(x,Y,x).
\]
Take Borel fields, continuous in the last argument $z$ in the cube.
Thus the supremum below may be taken over a countable dense set.
At level $j<K$ impose three conditions.
\begin{itemize}\setlength{\itemsep}{0pt}
\item A list $C\subset D$, $|C|\le u^2$, is fixed for the field.
$P(x,y,\cdot)$ vanishes unless $h_c(x,y)=1$ for some $c\in C$.
\item $\Lip_z P(x,y,\cdot)\le\min(u,M_j)$ everywhere.
\item For every step and every $I$, with $\zeta=\eta$,
\begin{equation}\label{comp}
 \E_Y\sup_z|P(x,Y+v_{I},z)-P(x',Y,z)|\le u b_\zeta(I).
\end{equation}
\end{itemize}
At level $K$ take fields independent of $z$ with just \eqref{comp}
for $\zeta=2$ and the same size bound. For $u\ge n$ take all functions
on $D$ bounded by one at every level. Thus $N_K\ge n^{-\alpha}
\|\cdot\|_{\TV}$. The test classes increase with $u$.

\paragraph{One passage.}
Take inputs $f_i\in\T_{j,u_i}$ with $u_i=u\theta_i$.
Ignore $u_i<1$ and take zero errors there. We claim that for $j<K$
\begin{equation}\label{pass}
 \theta_i f_i=\sqrt e\,\E_\sigma\sigma_i f'_\sigma+
                  4\eta\theta_i e_i,\qquad
 f'_\sigma\in\T_{j+1,2u},\qquad e_i\in\T_{K,u_i/\eta}.
\end{equation}
At $j=K$ we stay at $(K,u)$ with zero error.
For $u\ge n$ just use the scalar product formula on the tests themselves.
Otherwise combine the fields pointwise into
$Q_\sigma=P_\sigma((\theta_iP_i)_i)$, with $P_\sigma$ the product in
Section 1. Its size is at most $\sqrt e$ and it obeys \eqref{comp} up to that factor because
$\sum_i\theta_i u_i=u$. Thus $Q_\sigma/\sqrt e$ works at level $K$.
At earlier levels $Q_\sigma$ has reading Lipschitz constant $\le\sqrt e\,u$.
Since the product rule sends the zero tuple to zero, the union of the
lists suffices, with size $\le\sum_i u_i^2=u^2$. An empty list gives zero.

Use that union for one averaging operator in the reading variable,
independent of the signs, with $(s,\tau)=(s_j,\tau_j)$,
\[
             \mathcal A P(x,y,\cdot)=
             \sum_{c\in C}\pi_c(x,y)T_c[P(x,y,\cdot)] .
\]
It preserves the support condition and does not increase size.
For a field of size $B_0$ satisfying \eqref{comp} with right side
$U b_\eta(I)$, its output has right side
$(U+B_0)b_\eta(I)$. Indeed, denoting the two reading functions
by $P_0,P_1$ and the corresponding weights by $\pi^0,\pi^1$, we have
\[
 \left\|\sum_c\pi^0_c T_cP_0-\sum_c\pi^1_c T_cP_1\right\|_\infty
 \le \|P_0-P_1\|_\infty+B_0\|\pi^0-\pi^1\|_1 .
\]
Take expectation and apply \eqref{choice}. The supremum
\emph{inside} the expectation in \eqref{comp} permits the averages
to depend on the noise. By \eqref{smooth}, $\mathcal A Q_\sigma/\sqrt e$
has reading Lipschitz constant at most $\min(2u,M_{j+1})$ and comparison
bound $(u+1)b_\eta\le2u b_\eta$. Read it to obtain $f'_\sigma$. At
the transition to $K$ set $z=x$ in the field itself. This adds at
most $2u\Delta$ to the comparison, covered by changing $\zeta$ to two.

It remains to check the cost for a single input. Where $P_i$ can be
nonzero, the weights sum to one and all contributing centres are good.
Thus
\[
 E_i(x,y)=(P_i-\mathcal A P_i)(x,y,x),\qquad
 |E_i(x,y)|\le2\tau_j M_j=2\eta .
\]
Elsewhere the same bound holds by vanishing. Its comparison bound is
$(2u_i+1)b_\eta+3u_i\Delta\le4u_i b_2$, counting the reading last
and using $u_i\ge1$. Thus $e_i(x)=\E_Y E_i(x,Y)/(4\eta)$ is a level $K$ test at
$u_i/\eta$, also if $u_i/\eta\ge n$. The list and its weights depend on the
inputs and the observation, but are independent of the signs. Thus
the same linear operator acts on every product, giving
\[
 \E_\sigma \sigma_i\,\mathcal A Q_\sigma
 =\mathcal A\big(\E_\sigma \sigma_i Q_\sigma\big)
 =\theta_i\,\mathcal A P_i .
\]
Reading at $z=x$ and averaging over $Y$ now gives \eqref{pass}.

\paragraph{Passing to the norm.}
Pair \eqref{pass} with $\mu_i$, sum and take independent suprema to get
\[
 \sum_i\theta_i F_{j,u_i}(\mu_i)
 \le \sqrt e\,\E F_{j+1,2u}(S)+4\eta\sum_i\theta_i F_{K,u_i/\eta}(\mu_i).
\]
At $K$ use only the first term at $(K,u)$. No measurable choice of fields in $u$ is needed, since only the
monotone support functions remain. Integration now gives
\[
 U_K\le\sqrt e\, V_K,\qquad U_j\le 2^\alpha\sqrt e\, V_{j+1}+4\eta^{1-\alpha} U_K\quad(j<K) .
\]
This proves \eqref{goal}. All Gaussian widths are unchanged.

\section{The two lengths}

For a half-turn $c,c'$ choose $k$ with $|c_k-c'_k|=1$.
Use the single centre $c$ and the field
\[
             \mathbf1_{\{F_c(x)\le4\}}\,[1-F_c(x)-Z_c(x,y)]_0^1
                           |z_k-c'_k| .
\]
Its support is inside $h_c=1$. The proof of \eqref{osc} applies
unchanged with $1$ in place of $2$, so for large $n$ it satisfies
\eqref{comp} at $u=1$. Its readings are one and zero. Hence the point
map $x\mapsto\delta_x$ has every required long distance at least one.

For a step, translating $Y$ by $v_{I}$ changes its law in $L_1$
by at most $C\sum_{a\in I}1/r_a$. Indeed integrate the absolute
directional derivative of the Gaussian density, which costs
$\sqrt{2/\pi}\|v\|_2/r_a$ per block. Apply this only to the final
bounded field. Using \eqref{comp} and then changing the reading costs
at most $u b_\zeta(I)+M_K\Delta$ more. Move exactly the blocks with
$r_a^{-1}\le u\Delta D_a$. These form a terminal interval. For $u<n$
the difference is therefore bounded by a numerical constant times
\[
 M_K\Delta+\min(1,u\Delta\zeta)
              +\sum_{a<K}\min(r_a^{-1},u\Delta D_a),
 \qquad \zeta=\begin{cases}\eta&j<K,\\2&j=K.\end{cases}
\]
For $u\ge n$ use two. Since
$\alpha\int_0^\infty\min(s,ut)u^{-1-\alpha}\dd u
=s^{1-\alpha}t^\alpha/(1-\alpha)$, the choice of $r_a$ gives
\begin{equation}\label{dist}
 N(\delta_x-\delta_{x'})\lesssim_{q,\lambda}
 M_K\Delta+n^{-\alpha}
 +\Delta^\alpha(\eta^\alpha+K\eta+\lambda^K).
\end{equation}

\paragraph{The qualitative argument.}
Take $\lambda=1/2$. Fix $K$, choose $\eta$ small enough that
$\eta^\alpha+K\eta+32\eta^{1-\alpha}\le2^{-K}$, then let $n$ grow.
At fixed $K,\eta,q$ all $M_j$ are at most powers of $\log n$ by
\eqref{scales}. Thus the normalised short length is $O_q(2^{-K})$
eventually, with absolute cotype bound. Taking increasing thresholds
for $K=1,2,\ldots$ suffices.

\paragraph{How many levels fit?}
Let $\lambda=B^{-\beta}$ and
$\eta=L^{-h}$ with $h\min(\alpha,1-\alpha)>\beta+2$.
From \eqref{scales},
\[
 M_{a+1}\lesssim L^5 r_a/(\eta\tau_a^3),\qquad
 \log M_{a+1}\le B\log M_a+C_{q,h}\log L,\qquad
 B=3+\frac{\alpha}{1-\alpha}=\frac q2+2 .
\]
Consequently $\log M_K\le C'_{q,h} B^K\log L$.
Choosing $K=\lfloor\log_B(c_{q,h} L/\log L)\rfloor$ with sufficiently
small fixed $c_{q,h}>0$ ensures $M_K\le n^{(1-\alpha)/4}$ and
$\lambda^K\asymp_{q,\beta}(\log L/L)^\beta$.
Then $32\eta^{1-\alpha}\le\lambda^K$ and \eqref{dist} gives the theorem's
short bound. Indeed $M_K\Delta^{1-\alpha}\le n^{-(1-\alpha)/4}$ and
$n^{-\alpha}\Delta^{-\alpha}\lesssim n^{-\alpha/2}$.

\section{The endpoint and the common conclusion}

At $q=2$ the scale measure is concentrated at infinity. A list of
size $u^2$ then gives no information. We use a Gaussian envelope to implement the scheme of Section~1.
We use only the classes at $u=\infty$, taking zero tests
at finite scales. At level $K$ take all tests bounded by one, so
$N_K$ is total variation.
At $j<K$ use all tests
\[
 f(x)=\int b_x(w)P(w,x)\dd w,\quad
 |P(w,z)|\le a(w),\quad \Lip_z P(w,\cdot)\le M_j a(w),
 \quad a\ge0,\quad \|a\|_2\le1,
\]
with measurable fields and $b_x$ the positive square root of the
density of $N(x,r^2 I_d)$, $r=1/\eta$. Put $M_0=1$.
Completing the square gives
$\ip{b_x}{b_c}=\exp(-\|x-c\|_2^2/(8r^2))$.
So $\|b_x-b_{x'}\|_2\le\|x-x'\|_2/(2r)$, and every short difference
is at most $\eta+M_j\Delta$. The field $b_c(w)|z_k-c'_k|$ detects
the same half-turn as before.

\paragraph{Choosing a centre.}
Given $a$, set $R=r\sqrt{8\log(2/\eta^2)}$. Among points with
$\ip{b_x}a>\eta$ choose a maximal $R$-separated list of size $l$.
By squaring the sum of its $b_c$'s,
$l^2\eta^2\le l+l^2\eta^2/2$, so $l\le2/\eta^2$.
Let $c(w)$ be a nearest list member to $w$ with fixed tie breaking
(arbitrary if empty). Then
\begin{equation}\label{loc}
 \int_{\{\|x-c(w)\|_2>4R\}} b_x(w)a(w)\dd w\le\eta .
\end{equation}
Indeed only $x$ with $\ip{b_x}a>\eta$ matter, and each has a
list point within $R$. To favour a competitor farther than $4R$, the
observation must cross a bisector at distance at least $3R/2$ from
$x$, by the difference of squared distances. Under $b_x^2\dd w$ the
union has probability $\le (2/\eta^2)e^{-9R^2/(8r^2)}\le\eta^2$.
Cauchy--Schwarz proves \eqref{loc}.

\paragraph{The same product and smoothing.}
For inputs choose $a=(\sum_i\theta_i^2a_i^2)^{1/2}$ and use
\[
 Q_\sigma=a P_\sigma((\theta_i P_i/a)_i),\qquad
 P'_\sigma=e^{-1/2}T_{c(w)}Q_\sigma ,
\]
with value zero at $a=0$, $\tau=\eta/M_j$, $s=\lceil(4R/\tau)^2\rceil$
and $M_{j+1}=C_0\sqrt{s}/\tau$. By \eqref{smooth} these are admissible
outputs $P'_\sigma$ with envelope $a$, using only boundedness of
their readings if $j+1=K$. To estimate all errors at once, put $V(w,z)=(\theta_i P_i(w,z))_i$.
Extracting the coefficient of each sign as in Section~3 gives
\[
 \big(\theta_i f_i(x)-\sqrt e\,\E_\sigma\sigma_i f'_\sigma(x)\big)_i
 =\int b_x(w)\big[(I-T_{c(w)})V(w,\cdot)\big](x)\dd w .
\]
The vector $V(w,\cdot)$ has Euclidean norm at most $a(w)$ and Lipschitz
constant at most $M_j a(w)$. When $\|x-c(w)\|_2\le4R$, the centre is
good. The averaging in \eqref{smooth} then changes the vector by
at most $2\eta a(w)$ in Euclidean norm. Elsewhere use $2a(w)$.
By $\ip{b_x}{a}\le1$ and \eqref{loc}, the integral has norm at most
$2\eta+2\eta=4\eta$, independently of the number of inputs.

Pairing costs at most $4\eta\sum_x\|(\mu_i(x))_i\|_2\le4\sqrt3\,\eta V_K$.
Here $\|t\|_2\le\sqrt3\,\E|\sum\sigma_i t_i|$ follows by interpolating
the first and fourth moments and expanding the fourth moment.
The same inequality gives $U_K\le\sqrt3 V_K$. This proves \eqref{goal}.

Choose $h>\beta+2$ and put
\[
 L=\log(4n),\qquad \eta=L^{-h},\qquad \lambda=2^{-\beta},
 \qquad K=\lfloor\log_2(cL/\log L)\rfloor .
\]
Since $M_{j+1}\lesssim R M_j^2/\eta^2$ and $R$ grows at most
polynomially in $L$, the calculation of Section~4 with $B=2$ gives
$M_K\le n^{1/4}$ for sufficiently small fixed $c>0$.
Thus $32\eta\le\lambda^K$, and summing the short bounds gives
$O_\beta(\eta+M_K\Delta+\lambda^K)$ as required.

\paragraph{One space for all dimensions.}
Let $X_n=(\R^D,N)$ and take $X=(\bigoplus_n X_n)_{\ell_q}$ over
the sufficiently large $n$. This is separable and complete. For
$v_i=(v_{i,n})_n$, componentwise cotype followed by Minkowski gives
\[
 \left(\sum_i\|v_i\|^q\right)^{1/q}
 \le 2^{1+\alpha}\lambda^{-1}
 \left(\sum_n\left(\E\left\|\sum_i\sigma_i v_{i,n}\right\|\right)^q
 \right)^{1/q}
 \le 2^{1+\alpha}\lambda^{-1}\E\left\|\sum_i\sigma_i v_i\right\|.
\]
Each map takes values in its own summand. This proves the theorem.\hfill$\square$

\begin{proof}[Proof of the corollary]
Precompose $f$ with coordinatewise
rounding $t\mapsto\lfloor mt/M\rfloor\bmod m$. Half-turns are exact.
On integer lifts each coordinate of a step changes by at most
$\lceil m/M\rceil$, so by padding with zeros this many simultaneous
ternary steps suffice. If $D$ is the constant in the short bound,
\eqref{metric} gives
\[
 n^{1/q}\le \Gamma (m+M)D m^{-\alpha}
       \left(\frac{\log\log n}{\log n}\right)^\beta .
\]
Divide by $m^{1-\alpha}\asymp n^{1/q}$ to obtain the claim.
\end{proof}

For fixed $\Gamma>0$ the lower bound on $M/\sqrt n$ therefore
diverges. Taking $M$ to be the first multiple of four above any
prescribed $A\sqrt n$ rules out $\delta=0$ in \cite[Theorem 1]{B}.
The same rounded map works for every probability law on ternary
steps, since the short bound holds pointwise.

\clearpage
\section{What interpolation accounts for}

The terminal space above two has an exact description by a classical
couple. On the vector space of bounded measurable fields $P(x,y)$
put $A(P)=\sup|P|$ and
\[
 J(P)=\max\left\{A(P),\ \max_{x,x',I}
 \frac{\E|P(x,Y+v_{I})-P(x',Y)|}{b_2(I)}\right\},
\]
where the second maximum uses the prescribed steps. These two
norms are equivalent for fixed $n$. Write
$\Phi_\mu(P)=\sum_x\mu(x)\E P(x,Y)$.
For $u\ge1$,
\[
 F_{K,u}(\mu)
 =K(u,\Phi_\mu;A^*,J^*)
 =\inf_{\Phi_\mu=\Phi_0+\Phi_1}
       \big(\|\Phi_0\|_{A^*}+u\|\Phi_1\|_{J^*}\big).
\]
Indeed the test constraints are $A\le1$, $J\le u$. Even for $u\ge n$
they realise every bounded scalar test of size one, using fields
constant in $y$, since $2n\Delta\ge2$. Extend the functional on the
diagonal $(P,P)$ by Hahn--Banach for the norm $\max(A(P_0),J(P_1)/u)$.
The two components of the extension give the displayed infimum.
For $u\le1$ this $K$-functional is $u\|\Phi_\mu\|_{J^*}$.
Thus $N_K$ is a truncated real interpolation norm, equivalent up
to a factor $1/(1-\alpha)$ to the full integral with the same
normalisation. The product proof of cotype here works for every
functional on this couple, by applying it directly to the fields.

\paragraph{Why we retain the noise.}
The final scalar tests can be replaced by their closed convex hull,
since only their support function matters. Extracting a sign coefficient
commutes with averaging over the noise. The product itself need
not commute with that average. For instance let $Z$ be uniform on $\{0,1\}$ and
take three equal entries $a_i=tZ$, $0<t\le1/\sqrt3$. Then
$\E P_{+++}(a)=3t/2-t^3/2$, whereas $P_{+++}(\E a)=3t/2-t^3/8$.
Keeping the noise lets us compare the products at two positions
by translating every input on the same probability space. This
preserves the transport bound \eqref{comp} until the final average.

The supremum in \eqref{comp} makes the bound uniform in the reading.
It therefore survives smoothing even when the
chosen centre depends on the observation. The Gaussian widths stay
fixed as the reading resolution changes according to \eqref{scales}.
We make no claim of optimality for $B$ or the cotype constant.

\section*{AI and formalisation}
OpenAI's Codex was used extensively to develop the proof, write the
manuscript and construct the Lean formalisation.

The proofs are on GitHub in
\nolinkurl{BroadbentJim/lean-sharp-metric-cotype} at tag \texttt{2.0.0}
(commit \texttt{c168cbcaf634}). Lean~4.36.0 verifies both lemmas.
In the \texttt{SharpMetricCotype} namespace, the theorem is
\texttt{keep\_the\_noise}. The declaration \texttt{arbitrary\_ternary\_law}
proves the corollary for every positive even side and every probability
law on ternary steps.

The formal proof uses discrete smoothing on a box grid. At two it
uses a finite table preserving the Gaussian overlaps and likelihood
comparisons needed for centre selection. The interpolation discussion
in Section~6 is outside the verification.

\end{document}